\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[hmargin=1in,vmargin=0.83in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,xcolor}
\definecolor{ink}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfstartview=FitH,pdfcreator={},pdfproducer={}]{hyperref}
\pdftrailerid{}
\newtheorem{corollary}{Corollary}\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\TF}{\mathrm{tf}}
\newcommand{\R}{\mathbb R}
\newcommand{\gH}{\mathsf H}
\newcommand{\gT}{\mathsf T}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi: #1}}
\allowdisplaybreaks[1]
\makeatletter
\g@addto@macro\@settitle{%
  \nobreak\vskip 7pt
  {\centering\normalfont\small\itshape
   An Obstruction in Every Admissible Coordinate System\\
   and a Universal Bound for the N-Body Problem\par}}
\makeatother
\hypersetup{pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}}
\begin{document}

\title[Einstein and Infeld's proof and decay at infinity]{Einstein and Infeld's 1949 Proof of Gravitational\\
Motion Can Be Repaired, but Its Expansion\\
Cannot Keep Decaying at Infinity}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{2 January 2027. \href{https://doi.org/10.5281/zenodo.25907028}{DOI 10.5281/zenodo.25907028}}
\begin{abstract}
Moffat observed in 1959 that two coordinate conditions can fail to give decay of the expansion coefficients. Can a different choice postpone failure indefinitely? If $m$ is the first nonpolynomial harmonic mass moment degree, the spatial vacuum equations preclude simultaneous differentiated decay through order $L(m)=2\lceil(m+3)/2\rceil$ in every admissible chart. A rotating regular $N$-gon attains $L(N)$ in the second Einstein--Infeld gauge. A Newtonian moment theorem gives the uniform upper bound $\lfloor3N/2\rfloor+2$ for $N\ge3$ and the sharp bound $L(N)$ through eight bodies. To construct the examples we compute the five terms omitted in the 1949 dipole iteration and give a corrected formal construction on punctured slices, following Moffat and Kerr. The obstruction concerns individual near-zone coefficients. It does not rule out asymptotic flatness of an exact metric.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

A rotating binary has a varying quadrupole. An equilateral triangle of equal masses can rotate with constant quadrupole, and a rotating square also has constant octupole. How far can such symmetries postpone the first failure of decay in a slow-motion expansion? We bound the delay without requiring the higher fields to inherit the symmetry. Rotating regular polygons then give sharp examples.

Einstein and Infeld \cite{EI} derive the motion of point singularities by solving successively on punctured spatial slices. To construct examples we need their iteration with the contribution of five dropped terms restored. Damour, Soffel and Xu \cite{DSX} attribute the objection to Moffat and Kerr \cite{MK}. We compute the combined surface contribution and specify the correction at each step.

The obstruction has two logically separate parts. The argument for a given $m$ uses the field equations and the chart assumptions alone. The conversion to a bound in $N$ uses the Newtonian moment theorem of \cite{M0}. Neither step uses the matching to the first outgoing wave in Section~\ref{waves}.

Moffat \cite[pp.~780, 783--785]{M} already identified a failure of coefficientwise decay. His (5.37)--(5.38) include auxiliary sources. When the auxiliary terms vanish, the two divergence equations agree with $\gH$ in \eqref{hier}. His one-particle calculation (5.59)--(5.61) illustrates why the linear temporal terms need not decay. It does not determine the first surviving multipole of a centred many-body system. For the alternative conditions (5.63)--(5.64), corresponding to $\gT$, he traced the difficulty to the spatial equations. He left open whether another coordinate choice could restore decay. Within the admissible vacuum class of Section~2 we give a negative answer and bound the order at which simultaneous differentiated decay must fail. This does not resolve the boundary problem for Moffat's modified equations or the uniqueness of the motion. The growth concerns the near-zone expansion \cite{PB,Bl}, not the asymptotics of a summed metric.

\subsection*{Main results}
A physical time derivative acts as $\lambda\partial_t$. We work in units with Newton's constant one and use signature $(+---)$. Put $L(n)=2\lceil(n+3)/2\rceil$.
\begin{enumerate}
\item \emph{Obstruction.} Let $m\ge2$ be the first degree for which the Newtonian potential has a multipole that is not polynomial in time. Theorem~\ref{free} shows that some coefficient through power $L(m)$ fails the differentiated decay condition of Section~\ref{sec:exterior}. This holds in every chart satisfying the leading-field, order and decay assumptions stated there. The higher fields need not share any symmetry of the bodies.
\item \emph{Number of bodies.} By \cite{M0} one has $m\le D(N)=\max(N,\lfloor3N/2\rfloor-2)$ for all positive masses, and $m\le N$ whenever $N\le8$. So failure occurs by order $L(D(N))\le\lfloor3N/2\rfloor+2$ for $N\ge3$. For equal masses or periodic motion the bound is $L(N)$ (Corollary~\ref{count}).
\item \emph{Correction of the dipole iteration.} Proposition~\ref{flux} gives the omitted flux. Theorem~\ref{formal} solves the formal vacuum equations on punctured slices at every order, with corrected centres and torque balance, for every collision-free Newtonian motion.
\item \emph{Sharpness.} For equal masses on a rotating regular $N$-gon a formal solution has all coefficients through $L(N)-1$ decaying (Theorem~\ref{delay}, Corollary~\ref{polysharp}). For two bodies the order $6$ is attained by every circular binary. With repeated masses allowed but not all equal, Theorem~\ref{unequaltheorem} gives
\[
\begin{array}{c|rrrrrrrr}
 N &2&3&4&5&6&7&8&9\\\hline
 \text{attainable first failure}&6&6&8&8&8&10&10&12\\
 \text{upper bound}&6&6&8&8&8&10&12&14
\end{array}
\]
The last two columns give intervals of possible maxima.
\item \emph{Radiation.} The delayed growth is compatible with outgoing waves. Theorem~\ref{ret} matches the sharp examples to a leading retarded wave, whose power we compute. Proposition~\ref{raw} identifies an obstruction for a periodic past.
\end{enumerate}
Failure of decay here means that at least one near-zone coefficient violates the differentiated decay condition at a finite order. The expansion parameter indexes successive orders, not elapsed time. For a given $N$ one should use the even bound $L(D(N))$ and the refinements of Corollary~\ref{count}. The respective bounds at $N=5,6,7,8,9$ are $8,10,10,12,14$. For example, at $N=7$ the general degree estimate gives $D(7)=8$, whereas the sharper bound gives $m\le7$ and $L(7)=10$. The obstruction in Section~\ref{sec:exterior} is independent of the construction of examples in Sections~\ref{sec:formal}--\ref{unequal}.

\subsection*{Relation to the binary threshold}
Rendall \cite{R} showed that for a generic Newtonian solution the harmonic-gauge equations have no asymptotically flat solution at 2PN. In his simplest gauge the equations can be solved at 2PN and in general fail at 3PN. Theorem~\ref{free} covers every chart satisfying the assumptions of Section~\ref{sec:exterior} and ties the order of failure to the first nonpolynomial multipole. Poujade and Blanchet \cite[p.~2]{PB} describe the alternatives as 2PN and 3PN. The binary orders below agree with those levels in the usual component counting. A mixed component of order $\lambda^5$ enters at 2PN and a spatial component of order $\lambda^6$ at 3PN. The table gives powers of $\lambda$ in the two coordinate conditions of \cite{EI} for rotating regular polygons.
\begin{center}
\begin{tabular}{l|ccccc}
Number of equal masses &2&3&4&5&6\\ \hline
First failure in (9.3), $\gH$ &5&6&7&8&9\\
First failure in (9.8), $\gT$ &6&6&8&8&10
\end{tabular}
\end{center}
Our contribution is the exact delay when lower moments stay constant, its attainability for each $N$, and a finite upper bound for general aperiodic trajectories.

\subsection*{Why the intermediate equations matter}
The construction for sharpness requires a solvable iteration. The five terms are dropped in Appendix A.8 of \cite[p.~237]{EI}. Section~\ref{sec:dip} calculates the missing contribution $K_i$ on a surface about body $i$.

Two cancellations explain why the error can be missed. First, the pair contributions cancel on summing over bodies. Second, (8.29) of \cite[p.~224]{EI} sets a weighted sum of the added dipoles over approximation orders to zero for each body. For fixed leading masses and centres, $K$ is linear in the dipoles, so the corresponding sum of the missing terms also vanishes. Neither cancellation ensures that the flux about each body vanishes at each intermediate step, as the elliptic equations require. Equation~\eqref{jac} imposes this condition when solving for the centres. Appendix~\ref{app:binary} tests the printed rule on binary data. The worked calculation in Section~11 of \cite[p.~229]{EI} stops before this further use of the rule.

\section{An exterior obstruction with no symmetry of the higher fields}
\label{sec:exterior}

Let $\eta=\operatorname{diag}(1,-1,-1,-1)$ be the background metric, write $r=|x|$, and denote time derivatives by primes. Assume $g_{0i}=O(\lambda^3)$ and $g_{ij}=-\delta_{ij}+O(\lambda^2)$. In $g_{00}$ we fix the second order and exclude an order-three term. All subsequent integer powers are allowed, with no parity restriction. At each order we allow finite polynomials in $\log\lambda$, treating this logarithm as an independent formal variable. Decay is required separately for each logarithmic coefficient. We allow an arbitrary spatial coefficient at order two, without the trace-reversed restriction $U_2=0$ of (5.6). We prescribe the leading temporal field
\[
 g_{00}=1+\lambda^2 a+O(\lambda^4),\qquad
 a=-2\sum_{i=1}^N m_i|x-z_i(t)|^{-1}.
\]
No gauge is imposed on the other coefficients. Here and below the powers of $\lambda$ are formal. All estimates are on an exterior region for $t$ in a nonempty open interval, locally uniformly in time. A smaller time interval and a larger exterior radius may be used. Say $f=o_d$ if
\[
 \partial_t^q\partial_x^\alpha f=o(r^{-d-|\alpha|})
 \quad\text{for every }q\ge0\text{ and multi-index }\alpha .
\]
Use $O_d$ for the bounded analogue. Decay in this section means $o_0$. In the expansion class of Section~\ref{sec:ell}, convergence to zero implies this condition. No expansion in inverse powers of $r$ is required of the higher fields here.

Write the exterior Newtonian expansion as
\[
 a(t,r\theta)=\sum_{l\ge0} r^{-l-1} a_l(t,\theta),\qquad
 a_l(t,\theta)=-2\sum_i m_i |z_i|^l P_l(\theta\cdot\widehat z_i),
\]
using the continuous solid-harmonic interpretation at $z_i=0$. Here $P_l$ denotes the Legendre polynomial. The series and every differentiated finite-order remainder estimate follow from the convergent generating function outside a sphere containing the centres. A coefficient is polynomial in time if every component in a spherical harmonic basis is polynomial on the interval. Put
\[
 L(l)=2\left\lceil (l+3)/2\right\rceil .
\]

\begin{theorem}\label{free}
Suppose $m\ge2$ is the first degree for which $a_m$ is not polynomial in time. Then no formal vacuum metric as above can have all its coefficients in $o_0$ through power $L(m)$. In particular no symmetry, periodicity or time analyticity is required of any higher coefficient. The statement uses just a finite vacuum jet through that power.
\end{theorem}

\begin{proof}
Write $L=L(m)$. Assume simultaneous decay through $L$. Our coordinate changes may alter the spatial coefficient at order two and need preserve neither the mixed coefficients nor periodicity. We first put the metric in the following form with rapidly decaying temporal remainders.
\begin{equation}\label{sync}
\begin{aligned}
 g_{00}&=1+\lambda^2a+\sum_{k=4,5,\ldots,L}\lambda^k e_k,\qquad e_k\in O_{m+4},\\
 g_{0i}&=0,\qquad
 g_{ij}=-\delta_{ij}+\sum_{k=2,3,\ldots,L}\lambda^k(H_k)_{ij}.
\end{aligned}
\end{equation}
The temporal and spatial diagonal blocks are fixed through $L$, and the mixed block through $L-1$. This suffices. A mixed term at $L$ enters the linear spatial Ricci equation only with a time derivative, and hence first at $L+1$.

For $k=4,5,\ldots,L$ pull back by the identity plus a coordinate increment with covariant components $\xi_0=\lambda^{k-1}u$ and $\xi_i=\lambda^{k-2}v_i$, lowering with $\eta$. The spatial argument changes by $-\lambda^{k-2}v$ and the slow time by $\lambda^k u$. Denote the current coefficients of $g_{00}$ at $k$ and $g_{0i}$ at $k-1$ by $f,b_i$. The new coefficients at these orders are
\[
 f+2u'-v\cdot\nabla a,\qquad b_i+v_i'+\partial_i u .
\]
In particular, changing the spatial argument of the leading potential matters at this very order. The square of a time derivative of the spatial generator first occurs at $2k-2>k$. All other terms in these components are of higher order. The spatial coefficient at order $k-2$ may change by a symmetrized gradient. The pure temporal generator has no linear spatial effect on the background, and its quadratic spatial term $\partial_i u\,\partial_j u$ occurs at $2k-2>k$. We allow the spatial generator to change higher spatial coefficients as well.

Let $J$ be integration from a fixed interior time. Starting with $v^{(0)}=0$, take
\[
 u^{(n+1)}=\tfrac12 J(-f+v^{(n)}\cdot\nabla a),\qquad
 v^{(n+1)}=-J(b+\nabla u^{(n+1)}).
\]
Each pair kills the mixed term exactly. The remaining temporal coefficient is $(v^{(n)}-v^{(n+1)})\cdot\nabla a$. Since $\nabla a\in O_2$, the successive differences $v^{(n+1)}-v^{(n)}$ belong to $o_{3n}$ by induction, since one gradient acts on a product already gaining two powers. Choose $3n+2\ge m+4$. This is a finite construction, with no claim about convergence of the iteration.

On compact subintervals all primitives have the required derivative estimates. The generators are in $o_0$. Products and derivatives preserve this decay. Earlier temporal and mixed orders are unchanged. Each substitution preserves the starting powers, has a formal inverse and preserves the vacuum jet by covariance. The argument is confined to the exterior.

Let $\mathcal R$ be the linearized Ricci operator at the positive Euclidean metric,
\[
 2\mathcal R(H)_{ij}=\partial_i\partial_s H_{sj}
 +\partial_j\partial_s H_{si}-\Delta H_{ij}
 -\partial_i\partial_j\operatorname{tr}H .
\]
With the curvature sign chosen so the ordinary flat linearization is
$2R^{(1)}_{ij}=\partial_\alpha\partial_i h^\alpha{}_j+
\partial_\alpha\partial_j h^\alpha{}_i-\Box h_{ij}
-\partial_i\partial_j\operatorname{tr}_\eta h$, the spatial vacuum equations give
\begin{equation}\label{reverse}
 2\mathcal R(H_2)=-\nabla^2a,\qquad
 H_j''=-2\mathcal R(H_{j+2})-\nabla^2 e_{j+2}+\mathcal P_{j+2}
 \quad (2\le j\le L-2).
\end{equation}
Here $\mathcal P_{j+2}$ is twice the nonlinear spatial Ricci coefficient. Every monomial has at least two field factors drawn from $a$ (order two), the $H_i$ and the $e_i$, with exactly two derivatives. If $t_0$ of these are temporal the factor orders sum to $j+2-t_0$. Thus all orders are at most $j$. A factor of order $j$ is possible only with a single order-two partner and two spatial derivatives.

\smallskip
\noindent\emph{Decay after enough time derivatives.}
For integers $0\le d\le m+1$ and $j\ge2$ with $j+d\le L-\epsilon_j$, where $\epsilon_j=0$ for even $j$ and $1$ for odd $j$, we claim there is a finite $q$ such that
\begin{equation}\label{boot}
 \partial_t^q H_j\in o_d .
\end{equation}
We induct first on $d$, then on increasing $j$ for each $d$. The case $d=0$ is assumed. In the induction an estimate at derivative order $q$ includes every higher time derivative by definition of $o_d$. Thus for thresholds $q_i$ on the factors of a product, taking $\sum_i q_i$ derivatives suffices: no Leibniz summand can put fewer than $q_i$ on every factor. For $d>0$, set $e=\max(d-2,0)$. The Hessian of $e_{j+2}$ already has more decay than required. The other linear term in \eqref{reverse} has the desired estimate after enough time derivatives by the claim for $(e,j+2)$, since the two spatial derivatives gain two powers. For $d=1$, $j$ and $L-\epsilon_j$ have the same parity, so $j+2\le L-\epsilon_j$. For $d\ge2$ the required inequality follows by adding two to $j$ and subtracting two from $d$.

Any nonlinear monomial containing an $e_i$ is also harmless. For the remaining terms recall that all sufficiently high time derivatives of $a$ are in $O_{m+1}$, since every lower multipole is polynomial. Choose so many additional time derivatives that in each Leibniz summand at least one factor receives its required number. This is possible because there are only finitely many monomials and factors at a fixed order. If a monomial contains an order-$j$ factor, use depth $e$ on whichever factor receives enough time derivatives and use $o_0$ on the others. Both spatial derivatives are available. In a monomial with all factor orders below $j$, use depth $d$ on the selected factor, available by the inner induction since $i+\epsilon_i\le j+\epsilon_j$ whenever $i<j$. In either case, an $O$ estimate on the selected factor suffices because at least one other factor is $o_0$. These estimates hold with all additional derivatives by the same product rule. The equation for $H_j''$ proves \eqref{boot} with two more time derivatives. All substitutions and products at a fixed order involve only finite sums of logarithmic coefficients. This argument imposes no bound on the polynomial degrees of the lower moments.

Since $2+(m+1)\le L$, the claim yields $\partial_t^q H_2\in o_{m+1}$ for all sufficiently large $q$. The first equation in \eqref{reverse} then gives $\nabla^2\partial_t^q a\in o_{m+3}$. Choose $q$ also large enough to kill all lower multipoles. Its radial contraction is
\[
 \theta^\mathsf{T}\nabla^2\partial_t^q a\,\theta
 =(m+1)(m+2)r^{-m-3}\partial_t^q a_m(t,\theta)+O(r^{-m-4}).
\]
Thus $\partial_t^q a_m$ vanishes identically, contrary to the hypothesis.
\end{proof}

\section{Bounds in terms of the number of bodies}\label{sec:count}

Polynomiality of the multipole $a_l$ is equivalent to polynomiality of every mass-weighted harmonic moment $\sum_im_iH(z_i)$ of degree $l$, by the addition formula. The study \cite{M0} bounds the first degree for which this fails. We record what we use. Put
\[
 D(n)=\max\{n,\lfloor3n/2\rfloor-2\},\qquad
 d(n)=\begin{cases}n-1& n\ge6\text{ even},\\ n&\text{otherwise}.\end{cases}
\]

\begin{theorem}[\cite{M0}]\label{moments}
Let $N\ge2$ positive masses move without collision under Newtonian gravity on an open time interval. Some harmonic moment of degree $2\le m\le b$ is not polynomial in time, where one can take
\begin{enumerate}
\item $b=D(N)$ in general, $b=8$ for $N=8$, and $b=N$ for equal masses or a segment of a collision-free periodic orbit,
\item $b=d(N)$ for lists with at least two different masses in each of the following cases: $N\le7$; bounded collision-free motion for all time; planar motion; collision-free continuation to an infinite time end with nonzero centre-of-mass energy; masses sufficiently close to equal; one exceptional mass among $N-1$ equal ones with $N\not\equiv4\pmod6$ or $N=10$; one exceptional mass with $N=16$ or $22$ and a sufficiently small or large mass ratio; $N=8$ and a sufficiently large ratio of the largest to the smallest mass.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{count}
The first failure of simultaneous decay occurs by order $L(D(N))$, and by order $L(N)$ for $2\le N\le8$. For $N\ge3$ this is at most $\lfloor3N/2\rfloor+2$. It occurs by order $L(N)$ for equal masses and for periodic orbits, and by order $L(d(N))$ in the cases of Theorem~\ref{moments}(2). For $N\ge5$ one has $L(d(N))=L(N-1)$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{free} with the first nonpolynomial degree $m\le b$ and use that $L$ is nondecreasing. Since $L(n)\le n+4$, the bound for $N\ge4$ follows from $D(N)=\lfloor3N/2\rfloor-2$. For $N=3$ it is $L(3)=6$. For $N\le7$, equal masses give $m\le N$ and all other lists give $m\le d(N)\le N$. In particular $L(7)=10$ improves on $L(D(7))=12$. At $N=8$, the general estimate would give $L(10)=14$. Theorem~7 of \cite{M0} uses Lemma~6 there for eight distinct nonzero scaled vectors. Fewer such vectors require only the general bound through seven points. This gives $m\le8$ for arbitrary positive masses, hence $L(m)\le 2\lceil 11/2\rceil=12$. The rotating octagon attains this bound over all mass lists. For unequal masses Section~\ref{unequal} gives an example reaching ten. The argument supplies no universal degree-seven cutoff for unequal octets, so it does not lower their general upper bound to $L(7)=10$. For odd $N$ one has $L(N)=L(N-1)=N+3$, and for even $N\ge6$ the last statement is the definition of $d(N)$.
\end{proof}

\section{The dipole correction in the iteration}\label{sec:dip}
Use the conventions of \cite{EI} for spatial indices and slow time $t$. Suppress the perturbative order labels. Let $z_i$ be distinct centres, $m_i>0$ their constant leading masses and $S_i$ the auxiliary vector coefficients of (8.18). Set
\[
\psi_i(x)=|x-z_i|^{-1},\qquad
\varphi=-2\sum_i m_i\psi_i,\qquad
D=\sum_i S_i\cdot\nabla\psi_i.
\]
Equation (10.6) fixes the factor $-2$. The change in the relevant temporal metric coefficient is $-D$. For a smooth closed surface surrounding just $i$, write
\[
\Phi_i(T)=\frac1{4\pi}\int_{\Sigma_i}T\,\mathbf n\,dA
\]
with outward normal $\mathbf n$. This is the normalization for $2\Lambda$ in (8.25).

In matrix notation the change in (A.8,3), p. 237, is $L+\mathcal{N}$, where
\[
L=\partial_t^2\sum_i\bigl(S_i\otimes\nabla\psi_i+\nabla\psi_i\otimes S_i
             -I(S_i\cdot\nabla\psi_i)\bigr),
\]
\[
\mathcal{N}=\varphi\nabla^2D+D\nabla^2\varphi
 +\tfrac12(\nabla\varphi\otimes\nabla D+\nabla D\otimes\nabla\varphi)
 -\tfrac32 I(\nabla\varphi\cdot\nabla D).
\]
Here $\nabla^2$ denotes the Hessian. Einstein and Infeld drop $\Phi_i(\mathcal{N})$ in passing to (8.26), then choose $S_i''=C_i$ in (8.27), where $C_i$ is the flux before the change.

\begin{proposition}\label{flux} With $r_{ij}=z_i-z_j$ and $e_{ij}=r_{ij}/|r_{ij}|$, put
\[
 H_{ij}=\frac{3e_{ij}e_{ij}^{\mathsf T}-I}{|r_{ij}|^3}.
\]
The corrected flux after adding the dipoles is
\[
\boxed{C_i-S_i''+K_i},\qquad
\boxed{K_i=\Phi_i(\mathcal{N})=\sum_{j\ne i} H_{ij}(m_jS_i-m_iS_j)}.
\]

\end{proposition}\begin{proof} Define
\[
 B(u,v)=\nabla u\otimes\nabla v+\nabla v\otimes\nabla u-I(\nabla u\cdot\nabla v),
 \qquad P(f)=\nabla^2 f-I\Delta f.
\]
The product rule off the centres gives $\mathcal{N}=P(\varphi D)-B(\varphi,D)/2$. The flux of $P(f)$ vanishes since one can replace $f$ inside the surface by a smooth extension equal to $f$ throughout a collar, then use $\operatorname{div}P=0$. Also $\operatorname{div}B(u,v)=\Delta u\nabla v+\Delta v\nabla u$, so the remaining flux is independent of surface deformations avoiding the poles.

If $v$ is harmonic near $z_i$, the traction of $B(\psi_i,v)$ on a small centred sphere of radius $s$ is $-\nabla v/s^2$. The harmonic mean value formula gives $\Phi_i B(\psi_i,v)=-\nabla v(z_i)$. Differentiate in $z_i$ on a \textbf{fixed} surface with $v$ fixed. Since $S_i\cdot\nabla_x\psi_i=-S_i\cdot\nabla_{z_i}\psi_i$, this gives
\[
\Phi_i B(S_i\cdot\nabla\psi_i,v)=(\nabla^2 v)(z_i)S_i.
\]
The self term is zero by differentiating $\Phi_i B(\psi_i,\psi_i)=0$, using symmetry. The flux before differentiation vanishes by radial symmetry for every nearby pole position. Regular pairs have zero flux. Substitution yields $K_i$. The undifferentiated summand in $L$ equals $B(S_i\cdot x,\psi_i)$ and has flux $-S_i$ around $i$. Differentiating twice on a locally fixed surface gives $-S_i''$, including for moving centres. \end{proof}

\textbf{Smallest example.} Take $m_1=m_2=1$, $z_1=0$, $z_2=e_1$, $S_1=0$ and $S_2=e_1$. Then $K_1=-2e_1$ and $K_2=2e_1$. The unnormalized first integral is $-8\pi e_1$. In (A.8,5) the first row vanishes pointwise for these dipoles, so the reduction from (A.8,3) to (A.8,5) cannot preserve the flux. For a separation $d$ the magnitude becomes $2/d^3$.

\textbf{Independent check.} Vary $z_i$ by $-S_i/(4m_i)$. This varies $\varphi$ by $-D/2$. Differentiating the gravitational quadratic expression in (11.2),
\[
 -2\varphi\nabla^2\varphi-\nabla\varphi\otimes\nabla\varphi+
 \tfrac32 I|\nabla\varphi|^2,
\]
gives exactly $\mathcal{N}$. Differentiating the Newtonian flux $4m_i(z_i''-\sum_{j\ne i}m_j\nabla\psi_j(z_i))$ gives $-S_i''+K_i$. The coupling is the linearization of the Newtonian interaction. In particular, $\sum_i K_i=0$ by pairwise cancellation.

\section{The elliptic problem on a punctured slice}\label{sec:ell}
Write $\Omega=\R^3\setminus\{z_1,\ldots,z_p\}$. We use smooth fields admitting asymptotic expansions at each puncture and infinity in integral powers of the local radius, with polynomial dependence on its logarithm and finite spherical harmonic sums at each power. Only finitely many powers grow at each end. Remainders have the corresponding estimates under all radial Euler and angular derivatives. For families use translated coordinates at the moving poles, with smooth parameter estimates on compact collision-free time intervals. Use a fixed length scale in the logarithms. This class allows resonances and is closed under the differentiations and products below. Write $O_*(r^a)$ at infinity to allow a finite logarithmic factor with these derivative estimates.

\begin{lemma}\label{poisson}
The scalar Laplacian is onto this class. If the source is $O_*(r^{-3})$ at infinity a solution tending to zero exists. One may prescribe any finite list of singular homogeneous harmonic coefficients at the punctures, referring to log-free coefficients.
\end{lemma}
\begin{proof}
For a degree $l$ spherical harmonic $Y_l$,
\[
 \Delta(r^s Y_l)= [s(s+1)-l(l+1)]r^{s-2}Y_l.
\]
With polynomials in $\log r$ replace $s$ in the bracket by $s+\partial_{\log r}$. At one of the two simple roots one extra log power suffices. At each end invert just enough terms for the remaining source to be bounded near every pole and $O_*(r^{-5})$ at infinity. Cut off these particular solutions in disjoint ends. Convolve the remainder with $-1/(4\pi |x|)$. This potential is bounded locally and $O(r^{-1})$ at infinity by splitting the integral at radius $r/2$. In the decay case the exterior particular terms are $O_*(r^{-1})$.

For the expansion of the remainder potential, subtract more cut-off particular terms at any one end. Near a puncture the new right hand side extends with arbitrarily many prescribed finite derivatives by choosing the truncation deep enough. Boundedness removes a residual harmonic singularity after subtraction of a smooth local potential of that finite regularity. Interior elliptic regularity and Taylor expansion now give each desired finite order. At infinity apply the same argument after Kelvin inversion, which multiplies the transformed source by $|x|^{-5}$ in the inverted coordinate. Additional exterior terms may be taken $O_*(r^{-3})$ or smaller. Annular rescaling gives the differentiated remainders. The argument applies with parameters by local translation before differentiating the integrals, using cutoffs uniform on compact time intervals. Finally add derivatives of $1/|x-z_i|$ at each centre. These are regular at the others and decay at infinity.
\end{proof}

For a vector $v$ write
\[
 E(v)_{ij}=\partial_i v_j+\partial_j v_i-\delta_{ij}\Div v,
 \qquad \Div E(v)=\Delta v .
\]
Define $\mathcal T_i(T)=(4\pi)^{-1}\int_{\Sigma_i}(x-z_i)\times(T\mathbf n)\,dA$.
For vector sources use $\Phi_i(f)=(4\pi)^{-1}\int_{\Sigma_i}f\cdot\mathbf n\,dA$.

\begin{lemma}\label{lift}
Consider $\Delta U=f$, $\Div U=g$, where $U$ is a vector or a symmetric two-tensor, with $\Div f=\Delta g$. In the vector case the necessary and sufficient conditions are $\Phi_i(f-\nabla g)=0$. In the tensor case they are
\[
 \Phi_i(f-E(g))=0,\qquad \mathcal T_i(f-E(g))=0 .
\]
If a decaying componentwise Poisson solution exists and $g$ decays, the constrained solution can be chosen decaying.
\end{lemma}
\begin{proof}
Take a componentwise Poisson solution $U_0$ and write $W=\Div U_0-g$. It is harmonic. The flux of $\Delta U_0-\nabla\Div U_0$ vanishes in the vector case. In the tensor case $\Delta U_0-E(\Div U_0)$ is symmetric and divergence-free and has zero force and torque. In both cases extend $U_0$ smoothly across the surface interior using a cutoff in a collar to justify the assertions. The residual tests thus measure $\nabla W$ or $E(W)$.

A scalar pole $c\psi_i$ in $W$ gives flux $-c$. A vector pole $b\psi_i$ gives force $-b$. A dipole $A\nabla\psi_i$ in vector $W$ contributes only its skew part to torque. For $Av=a\times v$ the traction on a centred sphere of radius $s$ is $3a\times\mathbf n/s^3$, giving torque $2a$. For symmetric $A$ the angular average of $\mathbf n\times A\mathbf n$ is zero. All other contributions vanish by scaling and surface independence. For example, writing $W=-a\times\mathbf n/s^2$ gives $E(W)\mathbf n=3a\times\mathbf n/s^3$. The sphere average of $\mathbf n\times(a\times\mathbf n)$ is $2a/3$. Thus the angular condition is independent of force. In particular $E(a\times\nabla\psi_i)$ is a divergence-free test source on the punctured slice with zero force but nonzero torque for $a\ne0$.

We construct a harmonic field with divergence $W$ and subtract it from $U_0$. Write each singular harmonic term as $P(\partial)\psi_i$ with $P$ homogeneous of degree $l$. In the scalar case take the vector symbol $\nabla P/l$ for $l\ge1$. In the vector case a symmetric linear term $P(\xi)=A\xi$ lifts to $A$. For $l\ge2$ use the symmetric symbol
\[
 S_{ij}=\frac{\partial_j P_i+\partial_i P_j}{l-1}
 -\frac{\partial_i\partial_j(\xi\cdot P)}{l(l-1)}.
\]
Euler's identity gives $S\xi=P$. All these lifts decay. After the singular terms are removed the entire harmonic remainder is a polynomial by the polynomial growth bound. It vanishes in the decay case.

For the polynomial part, divergence from harmonic homogeneous fields of degree $l+1$ onto degree $l$ is surjective in both cases. Indeed, with the Fischer inner product $\langle x^\alpha,x^\beta\rangle=\alpha!\delta_{\alpha\beta}$, its adjoint is multiplication by $x$ or symmetric multiplication by $x$ followed by harmonic projection. A vanishing projection implies divisibility by $|x|^2$, since the adjoint of $\Delta$ is multiplication by $|x|^2$. Since $|x|^2$ is irreducible in $\mathbb R[x_1,x_2,x_3]$ and does not divide any $x_i$, applying this to each diagonal entry $x_iP_i$ (or $x_iP$) forces every component to be divisible by $|x|^2$. A harmonic polynomial with that property is zero by orthogonality. The adjoint is injective, as required.
\end{proof}

\section{Formal continuation and the choice of centres}\label{sec:formal}

Let $A_k,B_k,U_k$ denote respectively the scalar, mixed and spatial coefficients of the flat trace reversal of $g-\eta$ in the notation of (5.6) of \cite{EI}. The starting powers of $\lambda$ are $2,3,4$, respectively. The scalar and spatial powers are even and the mixed powers odd. A physical time derivative is $\lambda\partial_t$. Introduce $\sigma=1$ for (9.3), called $\gH$, and $\sigma=0$ for (9.8), called $\gT$. The coefficient equations in (9.5) and (9.9) read
\begin{equation}\label{hier}
\begin{aligned}
 \Delta A_k&=\sigma A_{k-2}''+P_k,\\
 \Delta B_k&=\sigma B_{k-2}''+Q_k,& \Div B_k&=A_{k-1}',\\
 \Delta U_k&=U_{k-2}''-(1-\sigma)E(B_{k-1}')+D_k,
 &\Div U_k&=\sigma B_{k-1}' .
\end{aligned}
\end{equation}
Absent coefficients are zero. Here $P,Q,D$ are exactly the three components of $2\Lambda'$ in (6.5), evaluated on lower coefficients. For clarity, these sources can be generated by taking the nonlinear part of the flat trace reversal of the Ricci equation with the normalization (7.8) of \cite{EI}. Each monomial has at least two field factors and exactly two derivatives in total. If $t_0$ derivatives are temporal, the sum of the factor orders is $k-t_0$. This follows by expanding $g^{-1}$ in $g-\eta$ in the terms of type $g^{-1}\partial^2g$ and $g^{-1}g^{-1}\partial g\,\partial g$.

At a stage with even $k\ge4$ solve $A_{k-2}$, $B_{k-1}$ and $U_k$ in that order. The compatibility $\Div f=\Delta g$ in Lemma~\ref{lift} is the contracted Bianchi identity. More explicitly, before imposing the divergence constraint the vector and spatial operators on the left are $\Delta-\nabla\Div$ and $\Delta-E\Div$. The right sides are $f-\nabla g$ and $f-E(g)$. Their divergences vanish by taking the temporal Bianchi component at order $k-1$ and then the spatial one at order $k$. The time derivatives involve already solved orders $k-2$ and $k-1$, respectively. All connection products and corrections from raising indices multiply lower residuals, as in (7.9)--(7.15) of \cite{EI}. Both gauges thus require a force and a torque test at each centre.

\begin{theorem}\label{formal}
Let particles of positive mass follow a collision-free Newtonian motion on a compact time interval. In either gauge there is a formal vacuum expansion \eqref{hier} on the punctured slices with those leading trajectories. The centres have even formal corrections. In coordinates translated to the corrected centres, the scalar coefficients can be chosen with zero log-free singular harmonic terms of positive degree. The mixed field may carry a skew dipole determined by angular balance up to initial data. A further singular spatial gauge choice can remove this coefficient. No limit at infinity is required here.
\end{theorem}
\begin{proof}
At leading order take
\[
 A_2=-4\sum m_i\psi_i,\qquad B_3=4\sum m_i z_i'\psi_i .
\]
These meet the divergence condition. At order four the spatial test tensor is
\[
 T_4=-E(B_3')-2\varphi\nabla^2\varphi-
 \nabla\varphi\otimes\nabla\varphi+\tfrac32 I|\nabla\varphi|^2 .
\]
Its force is
\[
 \mathcal F_i=4m_i\left(z_i''-\sum_{j\ne i}m_j\nabla\psi_j(z_i)\right).
\]
Indeed the last three terms equal $-P(\varphi^2)+B(\varphi,\varphi)/2$ in the notation of Section~\ref{sec:dip}. The intrinsic torque vanishes. The velocity dipole in $B_3'$ is symmetric, the self traction of the gravitational stress is radial and its cross traction is $O(s^{-2})$ on a sphere of radius $s$. The $P$ part has zero torque by the same collar argument. Thus Lemma~\ref{lift} gives $U_4$.

Suppose now $k\ge6$ is even. Choose $A_{k-2}$ by Lemma~\ref{poisson}. Its pole addition $-4\mu_i(t)\psi_i$ changes the vector test by $-4\mu_i'$ since the motion derivative of a monopole is a dipole. The vector Poisson source is unchanged. Integrate to kill that test and apply Lemma~\ref{lift} to $B_{k-1}$. One may set its skew harmonic dipole to zero provisionally since such a field has zero divergence.

Compute the spatial forces $f_i$ and intrinsic torques before changing the centres. A displacement $\lambda^{k-4}q_i$ first adds at the current scalar and mixed orders
\[
 \delta A_{k-2}=4\sum_i m_i q_i\cdot\nabla\psi_i,\qquad
 \delta B_{k-1}=4\sum_i m_i(q_i'\psi_i-z_i'(q_i\cdot\nabla\psi_i)).
\]
These are harmonic and $\Div\delta B_{k-1}=\delta A_{k-2}'$. Only the leading stress changes in the spatial tests, by its first variation. Indeed the new scalar enters the nonlinear expression only paired with $A_2$ without time derivatives, and the mixed change enters linearly through $-E(\delta B_{k-1}')$. This is also a direct derivation of the translated-centre correction. The spatial test changes by $\delta\mathcal F_i$ and its torque about $z_i$ by $q_i\times\mathcal F_i=0$, since the leading intrinsic torque vanishes for arbitrary paths. Differentiation uses fixed enclosing surfaces. The desired equation for $q$ is
\begin{equation}\label{jac}
 q_i''-\sum_{j\ne i}m_jH_{ij}(q_i-q_j)=-f_i/(4m_i).
\end{equation}
This linear system has a smooth solution for arbitrary initial data on the given interval. The change of variable $S_i=-4m_iq_i$ exhibits the same tidal operator as in Section~\ref{sec:dip}. The translated current here varies both velocity and position. Subtracting the mixed change (8.23) gives
\[
 4\sum_i m_i\big(q_i\otimes z_i'-z_i'\otimes q_i\big)\nabla\psi_i,
\]
a skew dipole. Thus the force agrees even though the torques need separate attention.

Finally add $a_i(t)\times\nabla\psi_i$ to $B_{k-1}$. Its contribution through $-E(\delta B_{k-1}')$ has zero force and torque $-2a_i'$ about $z_i$. Differentiating the moving pole also produces a degree-two multipole, invisible in both tests. Integrating half the outstanding torque determines $a_i$. Lemma~\ref{lift} gives $U_k$.

To implement centring precisely, write $Z_i=z_i+\sum_{j\ge1}\lambda^{2j}q_{i,2j}$. In the coefficient of $A(t,Z_i+y)$ of order $k-2$, translations of already computed lower terms by previously determined shifts are known. Before choosing $q_{i,k-4}$ prescribe the singular harmonic terms of $A_{k-2}$ to cancel these known contributions of degree at least one. There are finitely many. To rule out any extra singular harmonic modes, also subtract the finite singular harmonic part of the chosen particular solution where it is not prescribed. The new shift of $A_2$ cancels $\delta A_{k-2}$ at its own pole. The other poles are smooth there. Future shifts affect only later stages. The same convention can be used for the provisional mixed skew coefficient before angular balance. This is formal Taylor substitution away from $y=0$ followed by expansion at that end. It requires no convergence or uniform expansion across a pole.
\end{proof}

\subsection*{Removing the skew coefficient by a spatial coordinate choice}
There is a second version of Theorem~\ref{formal}. If one permits singular spatial gauge terms, the log-free skew dipole of the mixed coefficient can be set to zero in translated coordinates at every step as well. This is a statement about a field coefficient, not an invariant spin condition.

To prove it, first complete angular balance at stage $k$ as above. Write the total remaining centred skew coefficient in $B_{k-1}$ as $a_i\times\nabla\psi_i$. Apply a spatial coordinate change of order $k-2$, with covariant generator
\[
 v=\sum_i c_i(t)\times\nabla\psi_i,\qquad c_i'=-a_i .
\]
It is harmonic and divergence-free on the punctured slice. The changes through the relevant orders are
\[
 \delta U_{k-2}=E(v),\qquad
 \delta A_{k-2}=0,\qquad
 \delta B_{k-1}=v'.
\]
The derivative of the moving pole gives a degree-two harmonic multipole, leaving the degree-one skew change exactly $-a_i$. The earlier equations and gauges persist because $\Div E(v)=0$ and $\Div v'=0$. Lower coefficients in the translated-centre formulas are unchanged. At spatial order $k$ pullback may also change $U_k$. Covariance preserves vanishing of the spatial residual at this order since the map changes only space and all lower residuals vanish. To restore the spatial gauge, solve the vector Poisson equation for a spatial generator $w$ at order $k$ with
\[
 \Delta w=\sigma B_{k-1}'-\Div U_k
\]
using the transformed fields. Its change $E(w)$ has divergence $\Delta w$ and does not affect the lower equations. Equivalently one may discard the transformed $U_k$ and solve again since its existence before gauge fixing gives zero force and torque. Subsequent stages preserve the normalization in translated coordinates by the same recursion.

The cost is explicit. The spatial pure gauge $E(v)$ can contain terms of order $|x-z_i|^{-3}$, and $v'$ can contain a mixed quadrupole. The substitution is formal on compact sets off the centres and need not extend regularly through the particles. It would be unjustified to conclude that all higher singularities have been removed or to interpret this freedom as the physical absence of angular momentum.

\begin{theorem}\label{rotate}
For equal masses on a rotating regular $N$-gon, $N\ge2$, and for a circular binary of arbitrary positive masses, the formal construction can be made helically symmetric with fixed angular velocity and corrected radii. No independent skew dipole is needed. The same absence of a skew dipole holds for motions confined to one fixed line with velocities along it.
\end{theorem}
\begin{proof}
For the polygon the leading radius $\rho$ and speed $\omega>0$ satisfy
\[
 \omega^2\rho^3=\frac{m}{4}\sum_{j=1}^{N-1}\csc(\pi j/N),
\]
by radial projection. Solve at phase zero and transport by the rotation of angle $\omega t$ acting on space and all indices. Average over the finite polygon symmetries, including reflection in the orbital plane and reflection in a radial vertical plane combined with time reversal. Such averaging preserves all linear solves with equivariant data. Under the latter symmetry $B$ has an extra minus sign, while $A,U$ are even. At each vertex the scalar vector-flux test is odd under the combined reflection, so it is zero. A force must be radial. Torque transforms as an axial vector under both reflections. The horizontal one leaves only the vertical component, which the vertical reflection reverses. Hence the torque vanishes. Set the independent skew coefficient to zero in centred coordinates.

The acceleration residual for a common radius is $-\omega^2\rho+c/\rho^2$, with $c$ the right side of the preceding display. Its derivative is $-3\omega^2$ at equilibrium. This solves \eqref{jac} within the common radial corrections. For two unequal masses use signed radii on the rotating line. In centre-of-mass and separation coordinates the two radial derivatives are $-\omega^2$ and $-3\omega^2$. The same two reflections fix each body at phase zero. A zero skew coefficient is a choice of homogeneous data here. The vanishing torque ensures this choice is possible. For fixed-line motion use the full orthogonal group of the transverse plane. No axial vector is invariant and the forces are longitudinal. Solve \eqref{jac} along the line and retain the scalar pole correction as needed.
\end{proof}

These conclusions prescribe homogeneous data. Nonlinear particular terms, including singular ones, remain present. The construction neither restricts all fields to rational functions nor asserts uniqueness under arbitrary choices of homogeneous fields.

\section{Sharp thresholds for rotating polygons}\label{sec:poly}

Say that an order is decaying if every metric coefficient at that power tends to zero at spatial infinity. This is equivalent, order by order through any cutoff, to decay of the flat trace reversal. Take the helically symmetric class of Theorem~\ref{rotate} with the discrete rotational symmetry of the leading equal-mass polygon. Retain the displayed leading fields $A_2,B_3$ exactly. Allow all compatible higher homogeneous data in the expansion class of Lemma~\ref{poisson}.

\begin{theorem}\label{delay}
For a rotating regular $N$-gon the first power of $\lambda$ at which simultaneous decay through that power is impossible is
\[
 L_{\gH}=N+3,\qquad
 L_{\gT}=2\left\lceil\frac{N+3}{2}\right\rceil .
\]
In each case a formal solution exists whose coefficients through $L-1$ all decay. The same thresholds $5,6$ hold for unequal circular binaries in their leading centre-of-mass frame.
\end{theorem}

\subsection*{Decay estimates below the threshold}
Use a fixed Cartesian basis. Split the fields into time average and oscillatory part. For the construction impose helical and cyclic symmetry. A temporal frequency $j\omega\ne0$ has $|j|\ge N$ by the discrete symmetry. A spatial tensor of rank $s=0,1,2$ has index weights between $-s$ and $s$ under axial rotations. Thus a spherical harmonic at that frequency has degree $l\ge N-s$. This follows also by taking components in the basis $e_x\pm i e_y,e_z$ before rotating. In particular every decaying homogeneous oscillatory harmonic term of rank $s$ is $O(r^{-(N+1-s)})$.

Put $b_k=N+3-k$. For $k<N+3$ we claim the bounds
\begin{equation}\label{bounds}
 \text{average}=O_*(r^{-1}),\qquad
 \text{oscillatory part}=O_*(r^{-b_k}).
\end{equation}
They hold at orders two and three by the leading fields. The componentwise lower homogeneous exponents $N+1-s$ are at least $b_k$ since $k\ge s+2$. A spatial derivative improves decay by one, while a time derivative kills the average.

Here are details of the nonlinear estimate. In a product with $d\ge2$ factors of orders $k_i$ and $t_0$ time derivatives, choose one oscillatory factor $i$. Use exponent one for each other factor. The decay exponent of the differentiated product is at least
\[
 b_{k_i}+d-1+2-t_0
 = b_k+2+\sum_{j\ne i}k_j+d-1\ \ge\ b_k+5 .
\]
For an average produced by oscillations there must be at least two oscillatory factors. Using their two full exponents gives at least $2N+8-k$ before counting the other factors and their orders. Products of averages alone have exponent at least four. Consequently the nonlinear averages are $O_*(r^{-4})$ through the stated thresholds, and no nonlinear oscillatory product can affect the exponent $b_k+2$ of a leading Poisson source.

The second time derivative of order $k-2$ has exponent at least $b_k+2$. The spatial derivative in $E(B_{k-1}')$ gives the same estimate. The Poisson inversion formula in Lemma~\ref{poisson} now gives \eqref{bounds} at each successive order, allowing logarithms. For $b_k\ge1$ the sources are $O_*(r^{-3})$ or better. The prescribed divergence decays as well, so Lemma~\ref{lift} preserves decay. Changes of centres and other harmonic additions have the homogeneous bounds just given. This proves existence up to $N+2$ and the bounds for every decaying choice.

In $\gT$ the scalar and mixed equations lack the linear second time derivative. At $k\ge4$ their oscillatory exponents are at least $b_k+2$ whenever a decaying solve is made through $k=N+3$. Indeed the nonlinear exponent after inversion is at least $b_k+3$, and the corresponding homogeneous exponent is at least $b_k+2$. For even $N$, $N+3$ is a mixed order, so this gives one further decaying solve, with decaying divergence. The next spatial solve is permitted to grow. Later changes to lower fields in Theorem~\ref{formal} are decaying multipoles.

\subsection*{The nonzero modes}
Let $r=|x|$, $Z=x_1+i x_2$ and $e_+=e_1+i e_2$. Select temporal frequency $+N\omega$. In $A_2$ the leading component at that frequency is a nonzero multiple of $\overline{Z}^N/r^{2N+1}$, of degree $N$ and radial power $-N-1$. In $e_+\cdot B_3$ it is a nonzero multiple of $\overline{Z}^{N-1}/r^{2N-1}$, of degree $N-1$ and radial power $-N$. Indeed, in the binomial expansion of
\[
 (r^2+\rho^2-\rho\overline{Z} e^{i\theta_j}-\rho Z e^{-i\theta_j})^{-1/2},
 \qquad \theta_j=\omega t+2\pi j/N ,
\]
the first possible powers have nonzero binomial coefficients. For the mixed field the velocity supplies $i\omega\rho e^{i\theta_j}$. Summation multiplies both coefficients by $N$.

In $\gH$, use the scalar mode when $N$ is odd and the mixed mode when $N$ is even. Each successive two orders raise the radial power by two and retain the degree $l$ and frequency. At radial power $s$ the multiplier is
\[
 \frac{-N^2\omega^2}{s(s+1)-l(l+1)}.
\]
From the first inversion through power zero the denominator never vanishes, since $-l-1<s\le0$ and $l\ge1$. No homogeneous term of this same degree can modify the propagated power. The nonlinear estimate puts every nonlinear contribution strictly below it. At order $N+3$ the radial power is zero. The selected projection therefore cannot decay.

In $\gT$ project $U_4$ onto $e_+^i e_+^j$. This kills the trace term. The order-four source has a nonzero degree-$N$ harmonic term of power $-N-1$ from $-2(\partial_1+i\partial_2)(e_+\cdot B_3')$. Here $(\partial_1+i\partial_2)Z=0$ and $(\partial_1+i\partial_2)\overline{Z}=2$, so
\[
 (\partial_1+i\partial_2)\frac{\overline{Z}^{N-1}}{r^{2N-1}}
 =\frac{\overline{Z}^{N-2}}{r^{2N+1}}\big[2(N-1)r^2-(2N-1)|Z|^2\big].
\]
It is harmonic and nonzero. Thus $U_4$ contains a degree-$N$ term of radial power $1-N$. A free degree-$(N-2)$ harmonic can have the same radial power but is orthogonal to this projection in spherical degree. For $k\ge6$ the improved mixed bound puts $E(B_{k-1}')$ at exponent at least $b_k+4$. Only $U_{k-2}''$ propagates the selected leading term. The same inversion, now with $l=N$, reaches power zero for odd $N$ and power one for even $N$, without resonance since the last power is less than $N$. This proves the claimed impossibility.

\subsection*{An angular degree estimate in the first gauge}
There is a second proof of the $\gH$ obstruction that works without any symmetry of the higher fields within the expansion class. Give a term $r^s(\log r)^aY_l$ the number $s+l$. Products add these numbers at most, since degrees in a product of spherical harmonics are at most the sum of the degrees. Spatial differentiation lowers $s$ by one and increases $l$ by at most one. This follows by differentiating the corresponding solid harmonic times $r^{s-l}(\log r)^a$. Time differentiation does not increase the number. Radial Poisson inversion adds two. A decaying free harmonic has number $-1$.

We claim the maximum number allowed at even order $k$ is at most $k-3$, and at odd order $k$ at most $k-4$. This starts at $-1$ for $A_2,B_3$. A time-derivative pair followed by inversion raises the bound by two. For a nonlinear product of $d$ factors with $b$ odd-order factors and $t_0$ time derivatives, the upper bound after inversion is
\[
 k-t_0-3d-b+2 .
\]
This is at most $k-4$ and, at odd $k$, at most $k-5$ since $b+t_0$ is odd then. Thus equality at the stated maximum, after the leading orders, can come only from the linear second time derivative at the preceding order of the same parity. No resonance or logarithmic term from a lower number can move up to this maximum.

Apply this to the nonzero scalar or mixed component above. At $k=N+3$ the target term has radial power zero and degree $N$ or $N-1$, respectively. It has exactly the maximum number. Consequently even arbitrary asymmetric decaying lower harmonics cannot cancel it. The sharp $\gT$ upper bound without higher symmetry follows from the exterior argument in Section~\ref{sec:exterior}.
\subsection*{Unequal binary}
There is no half-turn symmetry in this case. Instead the leading mass dipole and total momentum are zero. Thus the oscillatory parts of $A_2,B_3$ have exponents at least $3,2$ and both of the selected frequency-two coefficients are proportional to the positive quantity $\sum_i m_i\rho_i^2$, where $\rho_i$ are distances from the rotation axis. Through order four the required exponent for any higher field is only one. At order five in $\gT$ the oscillatory part of $B_5$ may have exponent one rather than two, but its differentiated contribution is still $O_*(r^{-2})$ against the selected $r^{-1}$ source at order six. Hence the same argument gives $5,6$.
\hfill$\square$

\begin{corollary}\label{polysharp}
The later threshold in Theorem~\ref{delay} is optimal even if the higher coefficients have no symmetries and the chart is unrestricted beyond the leading temporal field, starting powers and derivative decay above. The same holds for the unequal circular binary with threshold six.
\end{corollary}
\begin{proof}
Every spherical harmonic of degree $l<N$ has azimuthal weights of absolute value below $N$. The cyclic sum leaves only weight zero, hence only constant coefficients for rigid rotation. The degree-$N$ term computed above is nonconstant and periodic. The unequal circular binary instead has constant mass and first moment and a rotating quadrupole. Apply Theorem~\ref{free} for the upper bound and the $\gT$ construction for attainability.
\end{proof}
\subsection*{General motions in the first gauge}
In $\gH$, with the standard $B_3$ and the expansion class, a first nonpolynomial mass multipole of degree $m$ already prevents simultaneous decay through $m+3$. For odd $m$ use the top degree term of $A_2$ in the argument of this section. For even $m$, $\Div B_3=A_2'$ makes some degree-$(m-1)$ term of $B_3$ nonpolynomial, since a spatial derivative of a decaying harmonic of degree $m-1$ is a decaying harmonic of degree $m$. Iterated time differentiation never kills a nonpolynomial coefficient, and the same nonresonant inversions give a term of power zero. The finite-source argument does not require an isolated spacetime, a radiation condition, or a hypothesis about behaviour at collisions outside the original interval.

\section{Unequal masses}\label{unequal}

Call the masses unequal if at least two differ. We maximize over that class, allowing repetitions. For a given number $N$ let $T_{\ne}(N)$ be the largest first failure order attainable by a formal solution in the chart class of Section~\ref{sec:exterior}. The finite upper bound makes this an integer maximum. A fixed mass list can have an earlier obstruction.

\begin{theorem}\label{unequaltheorem}
For two through seven bodies the respective values of $T_{\ne}(N)$ are $6,6,8,8,8,10$. For $N\ge8$,
\[
 L(N-1)\le T_{\ne}(N)\le L(D(N)),
\]
and $T_{\ne}(8)\le12$.
For every $N\ge5$ the maximum over each class of unequal lists or motions in Theorem~\ref{moments}(2) that contains the centred polygons below is $L(N-1)$. This assertion applies only for the values of $N$ admitted by each class. The examples can also carry the outgoing leading radiation of Section~\ref{waves}.
\end{theorem}

\begin{proof}
The upper bounds are Corollary~\ref{count}, with $L(d(N))=6,6,8,8,8,10$ for $2\le N\le7$. For a binary use Corollary~\ref{polysharp}. For $N\ge3$ place one positive mass $M_0$ at the centre of a rotating regular $n=N-1$ polygon of equal masses $\mu\ne M_0$. The case $n=2$ means two antipodal bodies. Add $M_0$ to the right side of the angular speed formula in Theorem~\ref{rotate}. The radial derivative remains $-3\omega^2$. At the centre the rotation and horizontal reflection force the vector residual to vanish, and the two reflections eliminate torque as at the vertices. The scalar flux changes sign under the time-reversing reflection. Hence the same induction works with the central position fixed. The central mass adds no oscillatory moment. All estimates and the nonzero mode in Theorem~\ref{delay} apply with $n$ in place of $N$. This gives first failure at $L(n)=L(N-1)$, which equals the upper bound for $N=3,5,6,7$. The central mass is arbitrary. So these examples occur with masses arbitrarily close to equal, with any ratio of one exceptional mass to the others, and in planar bounded motion of negative energy.

\smallskip
\noindent\emph{Four bodies.}
Rhombus central configurations belong to a classical family \cite{Rh}. We select a member by its quadrupole. At phase zero put unit masses at $(\pm a,0,0)$ and masses $b$ at $(0,\pm1,0)$. Their squared angular speeds agree precisely when
\[
 F(a,b)=\frac1{4a^3}-\frac b4+\frac{2(b-1)}{(1+a^2)^{3/2}}=0.
\]
Set $b=a^2$ to make the planar second moment isotropic. There is a root $1<a<2$, since $F(1,1)=0$, the derivative along the curve at one is $\sqrt2-5/4>0$ and $F(2,4)<0$. One such ratio is approximately $1.3201844$. The two angular-speed equations determine the two radial corrections at each stage. Indeed in ratio and overall scale coordinates their difference has nonzero ratio derivative $F_a=-3/(4a^4)-6a(b-1)/(1+a^2)^{5/2}$ with $b$ now fixed, and the common squared speed has nonzero scale derivative. The same reflection argument at the two axes as in Theorem~\ref{rotate} therefore gives a helical construction. Odd moments vanish by inversion and the degree-four moment of $(x_1+ix_2)^4$ has rotating amplitude $2(a^4+b)>0$.

We detail why the weaker discrete symmetry still gives decay through six in $\gH$. Write a superscript $\circ$ for the oscillatory part. The first fields satisfy
\[
 A_2^\circ=O(r^{-5}),\qquad B_3^\circ=O(r^{-4}).
\]
Indeed the total momentum is zero, the velocity-position matrix is constant by the isotropic planar second moment, and inversion eliminates the quadratic current moment. Use the componentwise Poisson solves with the reflections and spatial inversion. At order four the nonlinear oscillatory sources have exponent at least eight, since they involve two leading scalar factors and two spatial derivatives. The scalar time derivative term has exponent five. The oscillatory scalar monopole is excluded by helical symmetry. For $U_4$ a possible oscillatory monopole $C(t)/r$ has divergence $-C(t)\theta/r^2$, excluded by $\Div U_4=B_3'$. Inversion excludes both dipoles. Hence $A_4^\circ,U_4^\circ=O_*(r^{-3})$. At order five $B_3''$ is $O(r^{-4})$, the nonlinear oscillatory sources decay faster, and odd spatial parity excludes a monopole. Thus $B_5^\circ=O_*(r^{-2})$. At order six the second time derivatives have exponent at least three. The nonlinear sources have exponent at least four by the product estimate in Section~\ref{sec:poly}. All prescribed divergences decay. The average parts at these orders have the same $O_*(r^{-1})$ bound as before. The lifts preserve the symmetries by averaging. Theorem~\ref{free} forces failure by eight, and the coordinate construction below gives decay through seven.
\end{proof}

\section{The first outgoing wave}\label{waves}

The distinction between near and wave zones is essential. At fixed $r$ expand in $\lambda$. At fixed $R=\lambda r$ a term $\lambda^k r^s$ instead has order $k-s$, which we call its wave-zone order. Logarithms are retained separately. We prescribe a retarded field at the first time-dependent wave-zone order. This is a formal matching condition, in the spirit of the multipolar construction \cite{Bl,PB}. No boundary value at spatial infinity is imposed on a truncated near-zone sum.

\begin{theorem}\label{ret}
For the regular polygons, the unequal circular binary, the centred rings and the rhombus above, let $m$ be the first varying harmonic degree and $p=m+3$. There is an all-orders formal solution of the nonlinear punctured equations whose first time-dependent wave-zone order is $p$ and matches a purely retarded linear vacuum wave with nonzero transverse trace-free radiation. In a chart of Section~\ref{sec:exterior} all near-zone coefficients below $L(m)$ decay. Thus requiring this leading outgoing wave leaves the sharp examples intact.
\end{theorem}

\begin{proof}
\emph{The data to be matched.}
Use $\gH$ initially. In that gauge the linear part is the componentwise wave operator and the flat trace reversal satisfies the linear divergence condition. Through $k<p$ take the helical solution with the estimates already proved. Throughout this proof $h$ denotes the flat trace reversal, and all wave-zone orders refer to the metric perturbation. These estimates read $O_*(r^{k-p})$ on oscillations and $O_*(r^{-1})$ on averages. For an unequal binary the same estimates through order four follow from the constant mass dipole and zero total momentum. At each of these powers extract the oscillatory coefficient at radial power $k-p$.

All these extracted coefficients satisfy the homogeneous wave recursion
$\Delta h_k=h_{k-2}''$ at the indicated radial powers. Indeed any nonlinear term with an oscillating factor is lower by at least three powers in the source estimate of Section~\ref{sec:poly}. Static products do not enter this projection. All extracted coefficients are log-free. A new free decaying harmonic of degree $l$ enters at $k=p-l-1$, with power $-l-1$. Its successors have powers $-l-1+2j$, $j\ge1$, which cannot equal $l$ or $-l-1$. Thus no radial resonance occurs.

For each such free harmonic write its coefficient as a derivative of $1/r$ with symmetric trace-free tensor $C_L(t)$ of rank $l$ including its normalization. Here a multi-index $L$ is summed and the metric component indices are suppressed. Replace that seed and its successors by
\[
 \lambda^{p-l-1}\partial_{x_L}\frac{C_L(t-\lambda r)}r
   =\lambda^p\partial_{X_L}\frac{C_L(t-|X|)}{|X|},\qquad X=\lambda x .
\]
Denote the sum of the wave-zone expressions without $\lambda^p$ by $W(t,X)$. It is a finite sum with finitely many nonzero temporal frequencies by rotation of finite spherical harmonics. For clarity, $W$ here and below represents the flat trace reversal. Its temporal derivatives in wave coordinates have the same order as its spatial derivatives. The negative powers of its expansion at $R=0$ are exactly the extracted data by the recursion. In particular the additional odd Taylor terms of the retarded kernel introduce no new negative branch. For odd Taylor index $j$, $\partial_L r^{j-1}$ contracted with a trace-free tensor vanishes for $j-1<2l$.

The divergence of $W$ in the variables $(t,X)$ has no singular part. For orders $k<p$ this follows from the divergence equations. For the possible $R^{-1}$ term at $k=p$ one must also use $\Div B_p=A_{p-1}'$ and $\Div U_p=B_{p-1}'$. These hold in the original helical continuation. More explicitly, take the order-$p$ Poisson equations there and retain power $-2$ in their sources. The oscillatory sources at that power are the time derivatives of the power $-2$ terms at $p-2$. They have no degree zero by the recursion. A solution with no added growing harmonics therefore has at power zero the determined nonconstant angular part plus a spatial constant, exactly as for the retarded wave. To justify this choice even with the constraint, first solve componentwise with $O_*(1)$ growth. The divergence error tends to zero since the prescribed divergence decays. Lemma~\ref{lift} then needs only decaying lifts. Scalar and mixed fields needed at earlier powers have already been fixed by completing the helical stages through $p+1$. Constant changes at order $p$ have zero spatial derivative. This proves the $R^{-1}$ assertion.

Equivalently the divergence is a finite sum of outgoing multipoles with no singular powers. It vanishes identically. Indeed spatial differentiation gives derivatives of the same retarded kernel, traces reduce by the wave equation, and each nonzero trace-free rank would supply its own leading singular harmonic. Thus $W$ solves the linear vacuum system.

\smallskip
\noindent\emph{Nonzero radiation.}
Choose the sign of the frequency-$m$ component so its extreme angular factor is $\overline Z^m$. Let $e=(1,-i,0)$ and write $\partial_e=e\cdot\nabla_X$. At this frequency the scalar, mixed and spatial seeds have ranks at most $m,m-1,m-2$ respectively by their starting orders. Axial weight $m$ forces equality in each rank bound and forces all indices into the extreme weight line. With lower indices and $\Div B=A'$, $\Div U=B'$, this part of $W$ is consequently
\[
 W_{00}=\partial_e^m(F/R),\quad
 W_{0i}=e_i\partial_e^{m-1}(F'/R),\quad
 W_{ij}=e_i e_j\partial_e^{m-2}(F''/R),
 \qquad F=F(t-R).
\]
Here $F$ is a nonzero sinusoidal complex mode fixed by the mass moment. The real field includes its conjugate. In direction $\theta=X/R$ the transverse trace-free spatial amplitude at order $1/R$ is
\[
 (-1)^{m-2}(e\cdot\theta)^{m-2}
 \left(Pe\otimes Pe-\tfrac12 P(e\cdot Pe)\right)F^{(m)}(t-R),
 \qquad P=I-\theta\theta^{\mathsf T}.
\]
It is nonzero at $\theta=(1,0,0)$ and has nonzero retarded-time derivative. Trace reversal has no effect on this projection. In the original variables the wave scales as $\lambda^{m+2}/r$. This shows why growth of a Taylor coefficient in $r$ is compatible with radiation falling as $1/r$.

\smallskip
\noindent\emph{Continuing the nonlinear near-zone solution.}
Use all integer powers from now on. The harmonic hierarchy \eqref{hier} and its compatibility identities hold at each integer stage by coefficient comparison. The same force and torque correction works one stage at a time with $\lambda^{k-4}q_i$ at stage $k$. A new scalar at order $k-2$ can enter the order-$k$ nonlinear spatial source only beside the leading order-two scalar. A mixed change at $k-1$ cannot enter it nonlinearly. Thus the linear system \eqref{jac} is unchanged. At the earlier absent stages set the opposite-parity fields to zero until matching begins.

Write $W_k(t,x)$ for the term homogeneous of degree $k-p$ in the inner expansion of $W$, with its $\lambda^k$ suppressed. At every $k\ge p$ arrange in each component
\[
 h_k-W_k=O_*(r^{k-p-1})
\]
for the flat trace reversal. These conditions refer only to infinity, so templates can be cut off away from infinity before subtraction. Here are details of the start and induction.

At $p$ subtract $W_p$ in the componentwise Poisson equations. The remaining source is $O_*(r^{-3})$ and the remaining prescribed divergence is $O_*(r^{-2})$. Hence the residual can decay. This changes the existing order-$p$ fields only by homogeneous freedoms. In particular a spatial constant for $U_p$ is free, and changing the constant in $B_p$ can be accompanied by a linear spatial lift in $U_{p+1}$. More precisely, retain the helical choices for all orders below $p$ through stage $p+1$. At stage $p$ the difference in the spatial solution can be taken constant. At $p+1$ the order-$p$ mixed solution can likewise be adjusted by a constant. Its time derivative adds no force or torque, since $E$ kills spatial constants. No change of $U_p$ enters nonlinearly before $p+2$. Thus the earlier lower-order choices are consistent. The scalar at $p$ is solved at stage $p+2$ with its prescribed constant, and its pole corrections decay.

Generally set $d=k-p\ge0$. After removing the template the source is $O_*(r^{d-3})$ and the divergence datum is $O_*(r^{d-2})$. For the linear terms this follows by the wave recursion and the matched divergence, using the preceding powers. For nonlinear terms solely from stationary lower fields the bound follows from two spatial derivatives and two decaying factors. Otherwise choose a time-dependent factor at order $i$ with growth at most $r^{i-p}$ up to logs. Every other factor of order $j$ has growth at most $r^{j-3}$. Counting both derivatives as in Section~\ref{sec:poly} gives growth at most $r^{k-p-5}$. The argument also applies if new coefficients have secular time dependence.

Poisson inversion gives residual growth at most $O_*(r^{d-1})$, choosing no larger free polynomials. After the singular lifts in Lemma~\ref{lift}, the polynomial divergence error has degree at most $d-2$ and costs at most degree $d-1$ to lift. For $d=0,1$ there is no such polynomial error. The tests at each puncture are unchanged by subtracting a template cut off to zero there, and all pole corrections decay. This completes the induction. In converting from trace reversal to the metric the trace operation preserves the estimates.

\smallskip
\noindent\emph{Reaching the later threshold.}
For odd $m$, $p=L(m)$ and no further change is needed. For even $m$, $p$ is odd and the original helical scalar and spatial coefficients at $p$ vanish by parity. At power zero in $r$, the new retarded contributions to these two components can only be constants from rank-zero seeds at $p-1$. Indeed the nonconstant particular terms would be propagated from the absent parity at $p-2$. There is no oscillating scalar monopole by helical symmetry. There can be a spatial constant tensor, including its ordinary temporal trace contribution after undoing trace reversal. Denote the nondecaying ordinary metric terms at $p$ by $a_0(t), b_i(t,\theta), C_{ij}(t)$.

Use a covariant spatial generator $\lambda^{p-1}v_i(t,\theta)$ and temporal generator $\lambda^{p-1}u(t)$ with $v_i'=-b_i$, $2u'=-a_0$. The only earlier change is a spatial symmetrized gradient of order $p-1$, decaying as $r^{-1}$. Add at $p$ the covariant spatial generator $-C_{ij}x_j/2$ times $\lambda^p$. This removes $C$ and its time derivative first affects the next order. Products with the leading metric occur above $p$. Use a fixed inner cutoff and multiply the generators also by a smooth function of $\lambda r$ equal to one near zero and zero beyond a fixed positive radius. This does not change the near-zone coefficients at any fixed $x$. In the wave zone the change at order $p$ is pure gauge and is zero at large $R$, so the outgoing amplitude is preserved. All coefficients through $p$ now decay. Theorem~\ref{free} prohibits one further power.
\end{proof}

This step fixes the first time-dependent wave-zone order. It does not determine the entire nonlinear history.

\subsection*{Power in the highest frequency}
We compute a flux for the leading wave of Theorem~\ref{ret}. Use the usual cycle-averaged linear wave power in units $G=c=1$ \cite[Sec.~2.6]{SS}. The time derivative in that formula is $\lambda\partial_t$. For the rotating examples set
\[
 Q_m=\sum_a m_a\big(z_{a,1}(0)+i z_{a,2}(0)\big)^m,\qquad
 \sigma=m\omega .
\]
The complex mode and its conjugate together carry the following positive contribution to the power of the leading wave.
\begin{equation}\label{lum}
 \mathcal P_m=\lambda^{2m+6}
 \frac{2(m+1)(m+2)}{m(m-1)(2m+1)!}\,
 \sigma^{2m+2}|Q_m|^2 .
\end{equation}
Other frequencies contribute additively after averaging over an orbital period. In particular this calculation does not require their absence.

To check the normalization, expand $-4\sum_a m_a/|x-z_a|$ by translations of $1/r$. Since $z_a\cdot\nabla$ has coefficient $(z_{a,1}+i z_{a,2})/2$ along $\partial_e$, the complex mode in the proof has $F(u)=f_m e^{i\sigma u}$ with $f_m=-4(-1)^m Q_m/(2^m m!)$. For $v=\theta_3$, the Hermitian squared norm of the projected polarization tensor is
\[
 |Pe|^4-\tfrac12|e\cdot Pe|^2
   =\tfrac12(1+6v^2+v^4),\qquad |e\cdot\theta|^2=1-v^2 .
\]
For the real mode pair $h^{\rm TT}_m$, keep its $1/r$ term. Squaring and averaging gives twice the squared complex amplitude. Thus
\[
 \frac{r^2}{32\pi}\int_{S^2}
   \left\langle|\lambda\partial_t h^{\rm TT}_m|^2\right\rangle\,d\Omega
 =\frac{\lambda^{2m+6}\sigma^{2m+2}|f_m|^2}{16}
 \int_{-1}^1(1-v^2)^{m-2}(1+6v^2+v^4)\,dv .
\]
Write the quartic as the average of $(1+v)^4$ and $(1-v)^4$. The integral is $2^{2m+1}(m+2)!(m-2)!/(2m+1)!$ by the beta integral, proving \eqref{lum}. For a circular binary of separation $d$ and reduced mass $\mu$, $|Q_2|=\mu d^2$. The coefficient in \eqref{lum} agrees with the general mass multipole formula \cite{Th}, in which the moment $I_L$ of degree $l$ contributes $\alpha_l|I_L^{(l+1)}|^2$ with $\alpha_l=(l+1)(l+2)/(l(l-1)\,l!\,(2l+1)!!)$, since an extreme axial mode has $|I_L|^2=2^{1-m}|Q_m|^2$ for $l=m$. This recovers $(32/5)\lambda^{10}\mu^2d^4\omega^6$. The flux is a property of the matched wave. Deriving a corresponding loss of orbital energy requires an additional balance argument.
\subsection*{An obstruction for an eternal rotating past}
For the examples of Section~9, the nonzero periodic leading wave has strictly positive integrated squared news per cycle by \eqref{lum}. Consequently it cannot itself be the news of a history of finite total past flux. More precisely, assume the vacuum Bondi balance $M'(u)=-c_0\int|\mathcal N|^2 d\Omega$ with $c_0>0$ in the chosen normalization and a coefficientwise expansion in which the first news term is $\lambda^p\mathcal N_p$. If $\mathcal N_p$ is that periodic news on the entire past, the mass coefficient at $2p$ increases by the same strictly positive amount per cycle backwards. It cannot have a finite past limit. This uses only the balance identity, in the setting discussed in \cite{AS}. It does not rule out secular formal coefficients or identify the past limit of an exact solution from a nonuniform series. In particular, finite past energy at this order requires departing from that periodic past.

A second obstruction follows directly from the retarded integral, without assuming Bondi balance. Put $X=\lambda x$, $R=|X|$, $u=t-R$ and $p=m+3$ as in Theorem~\ref{ret}. Use the gauge $\gH$ before the final change of coordinates. Write $S_{2p}^{00}$ for the scalar source of the flat wave equation at outer order $2p$, after removing the common derivative factor $\lambda^2$. For a fixed observation event $(t,X)$ and $B_0>2|X|+1$ the far contribution is
\[
 -\frac1{4\pi}\int_{B_0<|Y|<B}
 \frac{S_{2p}^{00}(t-|X-Y|,Y)}{|X-Y|}\,dY .
\]
Only the large-radius portion of the integral matters here. We assume the lower exterior coefficients solve the vacuum equations and the linear divergence constraints through the indicated orders. We need no construction of an all-order exterior history.

\begin{proposition}\label{raw}
Suppose the exterior coefficients in $\gH$ below order $2p$ have a common periodic past in $u$, are stationary below $p$, and have the leading radiating order $p$ of Section~9. Assume on this past a uniform expansion $R^{-1}H(u,\theta,\log R)+O_*(R^{-2})$ at each lower order, with smooth periodic amplitudes polynomial in $\log R$ and the corresponding bounds under $\partial_u$, angular and fixed-$u$ Euler derivatives through order two. At order $p$ the varying amplitude has no radial log. Then the far part of the ordinary retarded integral for the scalar component at $2p$, cut off at radius $B$, has a nonzero term proportional to $\log B$, with bounded remainder.
\end{proposition}

\begin{proof}
At power $R^{-2}$ only quadratic products enter. A derivative at this power acts by $k_\mu\partial_u$ with $k=(1,-\theta)$ null. A pair of orders summing to $2p$ other than $(p,p)$ has a stationary factor, so contributes only a periodic derivative or zero. We calculate the mean of the remaining source directly. Use the ordinary metric perturbation at order $p$ before trace reversal, write $d$ for the derivative of its leading amplitude and $\tau=\operatorname{tr}_\eta d$. Then $k^\mu d_{\mu\nu}=\tau k_\nu/2$. Suppressing the radial factor, the linear Christoffel coefficient is
\[
 C^\alpha_{\mu\nu}=\tfrac12(k_\mu d^\alpha{}_\nu+k_\nu d^\alpha{}_\mu-k^\alpha d_{\mu\nu}).
\]
The derivatives of the quadratic Christoffel terms average to zero. Contracting the remaining terms gives
\[
 C^\alpha_{\alpha\beta}C^\beta_{\mu\nu}
 - C^\alpha_{\nu\beta} C^\beta_{\mu\alpha}
 =-\tfrac14 k_\mu k_\nu\big(d_{\alpha\beta}d^{\alpha\beta}-\tau^2/2\big)
 =-\tfrac14 k_\mu k_\nu |d^{\rm TT}|^2 .
\]
For the last equality take $\theta=e_3$. Then $d_{11}+d_{22}=0$, $d_{0A}=-d_{3A}$ for $A=1,2$, and $d_{00}+2d_{03}+d_{33}=0$. Substitution leaves just the transverse square. The null product is unchanged by trace reversal. Thus the mean scalar wave source at this power is a fixed nonzero multiple of $\langle |d^{\rm TT}|^2\rangle$, with nonzero angular integral by \eqref{lum}.

At a fixed event $(t,X)$ and integration point $Y=\rho\theta$ the source time argument in retarded coordinates is $t-2\rho+X\cdot\theta+O(\rho^{-1})$. Replacing it by the first three terms and $|X-Y|^{-1}$ by $\rho^{-1}$ costs an integrable error. The mean gives $\int^B d\rho/\rho$. Each zero-mean coefficient has a uniformly bounded periodic primitive, so its integral against $\rho^{-1}(\log\rho)^j$ converges by parts. This proves the claim.
\end{proof}

Only the unmodified far integral under the stated past asymptotics is excluded. A subtraction local at the origin cannot cure this divergence. A nonperiodic remote history or a separate prescription for a finite part at infinity is a different problem.

\section{Interpretation and priority}

Moffat \cite[p.~772]{M} explained why cancellation of the dipole sum does not ensure cancellation of the separate contributions to the motion. He cited the joint work \cite{MK} and his earlier note \cite{M58}. We rely here on the 1959 discussion for the attribution. Damour, Soffel and Xu \cite[preprint pp.~67--68 and reference 28]{DSX} identify a 1958 typescript by Moffat and Kerr \cite{MK} and point to \cite{M,K}. They relate the omitted contributions to their equation (4.21b). In our notation these are $m_jH_{ij}S_i$ and $-m_iH_{ij}S_j$ for each pair. Kerr describes the joint rebuttal in \cite{Kmemo}. The summary of Kerr's 1960 paper \cite{K} already reports seven physical equations of motion for each particle, covering energy, motion and angular momentum, and the integrability of the quasi-static field equations. The comparison with the 1960 article is limited to its published summary. We have not examined the unpublished typescript or established which individual steps of the iteration already appear in Kerr's full text. We claim no priority for the error, the two interactions, the seven conditions or the general idea of continuing the quasi-static equations. Moffat had also identified the decay problem in two gauges \cite[pp.~784--785]{M}. The results put forward here are the obstruction in every admissible chart (Theorem~\ref{free}), its consequence for $N$ bodies (Corollary~\ref{count}), the sharp thresholds (Theorems~\ref{delay} and~\ref{unequaltheorem}), and the first outgoing wave (Theorem~\ref{ret}). The appendices add quantitative tests of the printed rule on binaries.

Poujade and Blanchet \cite{PB} and Blanchet et al.\ \cite{BFN} already give all-order formal matching methods for extended sources. We claim no priority for that principle, the use of retarded multipoles, or the correction of their divergence. The issue here is compatibility of the exterior history with the individual puncture tests, the formal centre displacements and the sharp decay examples. Here we stop at the first outgoing wave and a necessary restriction on its past. We make no all-order matching claim. Theorem~\ref{free} only needs a finite number of exterior vacuum equations. The input on Newtonian dynamics is confined to Theorem~\ref{moments}.

Two other comparisons help to delimit the result. Oliynyk \cite{O} constructs dynamical Einstein--Euler solutions admitting post-Newtonian expansions. Alexakis and Schlue \cite{AS} show that under their regularity assumptions a smooth asymptotically flat time-periodic vacuum spacetime is stationary near infinity. Here the leading mass distribution alone may be periodic, and the obstruction occurs at a specified finite order even on a short time interval.

Formal solvability does not prove convergence, a global isolated radiating solution, uniqueness of the dynamics from vacuum alone, or the absence of a current dipole in general. The time-symmetric construction in Section~\ref{sec:poly} follows the parity convention of \cite[p.~215]{EI}. Section~\ref{waves} relaxes it to select the first retarded wave.

\paragraph{Which point limit is used?}
The moments above are those of the specified point trajectories. To compare the quadrupole formula with extended matter, let $Q_e$ denote a second moment at radius scale $e$, $Q$ the point moment and $D_e=(Q_e-Q)^{\TF}$. For the trace-free tangential projection $P_n$ in unit direction $n$,
\[
 \sup_{t,n}|P_n(Q_e'''-Q''')|\le \|D_e'''\|_\infty .
\]
Indeed the scalar trace restricts to a multiple of the tangent metric and the remaining projection is contractive in the Frobenius norm. A uniform third-derivative estimate therefore transfers this leading observable. Weak convergence of the densities alone gives no such estimate. For one Newtonian realization see \cite[Theorems 2 and 3]{SBscope}, where even initially spherical binaries can fail the corresponding fourth-derivative test. None of the puncture arguments uses that realization, and the projection estimate does not transfer the full hierarchy.

\appendix
\section{The binary obstruction and its sharp circular residual}\label{app:binary}
Let $R=S_1/m_1-S_2/m_2$. The eigenvalues of $H_{12}$ are $2/d^3,-1/d^3,-1/d^3$ for $d=|z_1-z_2|$. Hence under (8.27) the residual $K_1=-K_2=m_1m_2H_{12}R$ vanishes identically on an interval only if $R=0$ there. Thus a necessary condition is
\[
 C_1/m_1=C_2/m_2.
\]
For continuous inputs it is also sufficient for some choice of initial data, since one may set both scaled dipoles equal to a common twice antiderivative.

\begin{theorem} Take the sixth-order inputs as printed immediately after (12.8), with the second obtained by exchanging labels, and the pole choices (12.5). Evaluate these on any positive-mass noncollision Newtonian binary in any inertial Newtonian frame. The displayed necessary condition fails on every open interval in the sense that it cannot hold identically there.

\end{theorem}\begin{proof} Set $M=m_1+m_2$, $a=m_1/M$, $b=m_2/M$, $\nu=ab$, $\delta=b-a$, $p=M/d$ and $n=(z_1-z_2)/d$. Decompose the relative velocity $v=w n+u\tau$ with $u\ge0$, and the constant centre-of-mass velocity $V=x n+y\tau+z\ell$ in an orthonormal frame. For radial motion the transverse frame can be fixed. Write $v_1=V+bv$, $v_2=V-av$. Define
\[
 F=-\frac{d^2}{4M}(C_1/m_1-C_2/m_2).
\]
In the \href{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/S0008414X00035021\#page=24}{original scan, p.~232}, the expression between (12.8) and (12.10) has prefactor $-4m_1m_2$. Identify $\eta,\zeta$ there with $z_1,z_2$ and their time derivatives with $v_1,v_2$. The two derivative identities are
\[
 d^2\nabla_{z_1}(1/d)=-n,\quad
 d^2\nabla_{z_1}^3 d[v_2,v_2,\cdot]
 =\big[3(n\cdot v_2)^2-|v_2|^2\big]n-2(n\cdot v_2)v_2 .
\]
Thus $C_1=-4m_1m_2 A_1/d^2$, where
\[
\begin{aligned}
 A_1={}&-(|v_1|^2+\tfrac32|v_2|^2-4v_1\cdot v_2-(4b+5a)p)n\\
 &-4(n\cdot v_1)(v_2-v_1)-(n\cdot v_2)(3v_1-4v_2)\\
 &+\tfrac12\{[3(n\cdot v_2)^2-|v_2|^2]n-2(n\cdot v_2)v_2\}.
\end{aligned}
\]
With $A_2$ obtained by interchange including $n\mapsto-n$, one has $F=bA_1-aA_2$. Expansion and completion of squares give
\[
\begin{aligned}
 n\cdot F={}&(4+2\nu)p-(2-\nu)u^2+\tfrac{21+\nu}{10}w^2\\
 &+\tfrac52(x+\tfrac35\delta w)^2+(y+\delta u)^2+z^2,\\
 \tau\cdot F={}&u((4-2\nu)w+\delta x),\qquad \ell\cdot F=0.
\end{aligned}
\]
Consequently $n\cdot F\ge4\nu p>0$ whenever $u^2\le2p$. This holds everywhere for nonpositive relative Kepler energy, as well as for all radial motions.

On the maximal collision-free solution $F$ in fixed coordinates is analytic, since the Newtonian vector field is analytic there. If $F$ vanished throughout any open interval it would vanish throughout that solution. Write $h=du$ for the conserved magnitude of the relative angular momentum. If $u^2>2p$ everywhere then $d<h^2/(2M)$ and $d''=h^2/d^3-M/d^2>M/d^2$. Choose the time direction in which $d$ initially does not decrease. It remains bounded away from zero and the energy identity bounds the speed, so continuation is possible indefinitely in that direction. The positive uniform lower bound on $d''$ contradicts the upper bound on $d$. \end{proof}

The conclusion concerns applying the general induction rule to the printed input. Section 11, p. 229, explicitly stops short of that further induction in the worked example.

\subsection*{Sharp residual over a circular period}

For a circular orbit with $V=0$, $w=0$ and $u^2=M/d$, the unmodified input gives $F=(3-\nu)(M/d)n$. Write $P$ for the period. Since $n''=-(M/d^3)n$, the solution of the printed rule has
\[
 R=4(3-\nu)M n+A+Bt
\]
for arbitrary constant vectors $A,B$. On any interval $J$ of length $P$ including its endpoints,
\[
 \boxed{\min_{A,B}\max_{t\in J}|K_1(t)|=
 \frac{8(3-\nu)m_1m_2M}{d^3}}.
\]
Indeed $n\cdot K_1=(2m_1m_2/d^3)(4(3-\nu)M+n\cdot(A+Bt))$. At the beginning, middle and end of $J$, the radial directions are $n_0,-n_0,n_0$. The weighted mean with weights $1/4,1/2,1/4$ eliminates both affine constants. This bounds the maximum norm from below. Taking $A=B=0$ attains equality. With both masses and the separation set to unity the exact minimum is 44 in the normalized coefficient convention. This number is not a physical force measurement.

\section{Robustness under a constant radial correction}

For a noncircular binary the obstruction even survives replacing $F$ by $F+c n$ with any constant $c$. This covers a constant inverse-square adjustment to the relative forcing. It does not model arbitrary gauge or higher multipole changes.

For radial motion $p=w^2/2-E$ with energy $E$ constant and $w'=-M/d^2$. The radial expression plus $c$ is a quadratic in the varying $w$ with positive leading coefficient. For $h>0$ put $\eta=M/h$ and $k=4-2\nu$. Vanishing of the tangential component requires $\delta x=-kw$. If $\delta=0$ this makes the orbit circular. Otherwise use $x'=uy/d$ and $w'=u(u-\eta)/d$ to get $\delta y=-k(u-\eta)$. The component $z$ is constant. Substitute these into the radial component and use $p=\eta u$ and $w^2=2E+2\eta u-u^2$. The coefficient of $u^2$ is
\[
 -\frac32\left(\nu+\frac{k^2}{\delta^2}\right)<0.
\]
Since $u=h/d$ varies on every open interval of a noncircular orbit, this quadratic cannot vanish identically. Circularity is a genuine exception to the strengthened statement, since in the centre-of-mass frame a suitable constant $c$ then cancels $F$.

\subsection*{Reproduction}
The distributed PDF embeds \texttt{verify.py}, \texttt{audit.py} and \texttt{waves.py}. All three are also in the source archive. The companion script \texttt{verify.py} evaluates the five original terms on 15 surfaces, including displaced spheres. It checks the reduction on p.~232 of \cite{EI} symbolically, samples the polynomial lift in Lemma~\ref{lift}, and checks the radial recurrence denominators and nonzero propagated factors for $2\le N\le1000$. The additional script \texttt{audit.py} tests the coordinate substitution, decay induction, angular degrees, and moment reconstruction on finite examples. The script \texttt{waves.py} checks the orders in Corollary~\ref{count}, the rhombus, the outgoing radial recursion, the flux integral and the enlarged parity range. It also checks the quadratic Christoffel contraction in Proposition~\ref{raw}. These finite checks are not a formal verification of the induction or the exterior gauge comparison. The computations that enter the proof of Theorem~\ref{moments} accompany \cite{M0}.

\par\medskip
\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\enlargethispage{10pt}
\end{document}